\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{booktabs,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Periods and splitting fields of Jacobian torsors}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Periods, Indices and Splitting Fields of Torsors under Simple Jacobians},
  pdfkeywords={Weil-Chatelet group, period and index, Galois index, Jacobians, good reduction}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ind}{ind}
\newcommand{\etale}{\'etale}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Periods, Indices and Splitting Fields\\of Torsors under Simple Jacobians}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $N$ and $D$ be positive integers. A torsor under a geometrically
simple Jacobian over $\QQ$ can have period $N$ and index $D$ exactly
when $N\mid D$ and the two integers have the same prime divisors.
One Jacobian with geometric endomorphism ring $\ZZ$ suffices for any
finite list of such pairs. We realize each index by a closed point
and compute the least simultaneous splitting degree for products
of multiples, including after base change to a lattice of chosen
point fields. At each prime $p$ dividing the periods, the Jacobian
has good reduction. We compute the local Galois index from the
Frobenius action on the inertia image. For every fixed $p$, even at
period $p$, the ratio of the Galois index to the ordinary index
over $\QQ_p$ is unbounded as the genus varies. An explicit
plane cubic gives ordinary index three and Galois index six
over both $\QQ_3$ and $\QQ$.
\end{abstract}
\noindent\textbf{Keywords:} period and index, Galois index, Jacobians, torsors, splitting fields.

\noindent\textbf{2020 Mathematics Subject Classification:} 14G05, 14H40, 11G10, 11R34.

\section{The realization problem}

Let $T$ be a torsor under an abelian variety $J$ of dimension $g$
over a field $F$ of characteristic zero. Its period $\operatorname{per}T$ is the order
of $[T]$ in $H^1(F,J)$. For any nonempty variety $X/F$ its index
$\ind X$ is the gcd of the degrees $[E:F]$ of finite extensions with
$X(E)\ne\varnothing$. This is also the gcd of the closed point degrees.
A splitting field of a torsor is a field over which it has a point.
For $k\ge1$ we write $kT$ for a torsor representing $k[T]$.

If the period is $N$ and the index is $D$, then
\begin{equation}\label{eq:necessary}
                         N\mid D\mid N^{2g}.
\end{equation}
Indeed, restriction followed by corestriction gives the first
divisibility. The Kummer sequence lifts $[T]$ to $H^1(F,J[N])$.
Twisting the inclusion $J[N]\subset J$ by a lifting cocycle gives a
finite subscheme of $T$ of degree $N^{2g}$, proving the second.

For genus one, Clark and Sharif \cite{ClarkSharif} established
realization results for intermediate indices under rational
torsion hypotheses and for the maximal index over a fixed number
field. Sharif \cite[Theorem~1.2 in the preprint]{Sharif} realized
every pair $N\mid D\mid N^2$ for each fixed elliptic curve over a
number field. For higher-dimensional abelian varieties, see
\cite{ClarkA,ClarkIV}. Under strong principal polarization and
trivial Galois action on the N\'eron--Severi group,
Creutz \cite[Theorem~1.2]{Creutz} constructs classes of prime
power period with strictly larger index. Clark also obtains arbitrarily
large indices at fixed prime period over $\QQ$ by restriction
of scalars \cite[\S3.4 of the revised text]{ClarkA}. In particular,
his Proposition~18 gives a threefold example of period two and
index at least eight.

We prescribe the exact index on a geometrically simple Jacobian
over $\QQ$, with good reduction at all primes dividing the period.
The genus may vary. We exhibit a closed point of degree equal to
the index for each torsor and product constructed here. The general
attainment question for higher-dimensional torsors
\cite[\S2.3]{ClarkA} is separate.

\begin{theorem}\label{thm:pairs}
A pair of positive integers $(N,D)$ occurs as the period and index
of a torsor under a geometrically simple Jacobian over $\QQ$ if and
only if $N\mid D$ and $N,D$ have the same prime divisors. For any
finite list of admissible pairs we can use one Jacobian $J$ of a
smooth projective geometrically connected curve with a $\QQ$-point,
with $\operatorname{End}_{\overline{\QQ}}J=\ZZ$.
For every pair the index is attained by a closed point.
At each $p\mid N$ the Jacobian has good reduction, and
$p^{v_p(D)}$ divides the ramification index of every finite
splitting field of the torsor over $\QQ_p$.
\end{theorem}

There is a second question even over a local field. Define the
\emph{Galois index} $\ind_{\rm G}X$ by taking the gcd only over finite
Galois extensions giving points. For an abelian variety with good
reduction over a $p$-adic field, Lang and Tate \cite{LangTate}
characterized splitting for torsors of period prime to $p$ in
terms of ramification. Clark \cite[\S2.3]{ClarkA} gives examples
with unequal indices in this range and asks about equality for
period $p$ (and, in the revised text, for period divisible by $p$).
The case $s>1$ below answers both formulations in the negative.
Section~\ref{sec:cubic} gives a separate genus-one example that
can be read independently of the general construction.

\begin{theorem}\label{thm:gap}
Fix a prime $p$. For every $m\ge1$ there is a geometrically simple
Jacobian $J/\QQ$ with geometric endomorphism ring $\ZZ$ and good
reduction at $p$, and a $J$-torsor $T/\QQ$ of period $p$ and
index $p^m$, such that over $\QQ_p$
\[
 \operatorname{per}T=p,\qquad
 \ind T=p^m,\qquad
 \ind_{\rm G}T=p^m s,
\]
where $s$ is the least power of $p$ (including $1$) at least
$m$ for odd $p$ and at least $\max(1,m-1)$ for $p=2$.
Both local indices are attained by extensions of the indicated
kind. If $s>1$ there is no abelian splitting field over $\QQ_p$.
\end{theorem}

For instance, at $p=2$ and $m=3$ the least splitting degree is
eight and the least Galois splitting degree is sixteen. The
ratio is unbounded for each fixed $p$ as $m$ varies. For the obstruction to
abelian splitting at periods prime to $p$, see
\cite[Proposition~9]{ClarkAbelian}.

\subsection{A common field of smallest possible degree}
Fix integers $L\ge 2$ and $M\ge 1$. Consider the finite set of
admissible pairs $(N,D)$ such that
\begin{equation}\label{eq:range}
 N\mid L,\qquad \left\lfloor \frac{v_p(D)}{v_p(N)}\right\rfloor
                        \le M\qquad (p\mid N).
\end{equation}
This includes $(1,1)$. Write $A_p=v_p(L)$ for $p\mid L$ and put
\begin{equation}\label{eq:optimal}
             D_*=\frac{L^{M+1}}{\prod_{p\mid L}p}.
\end{equation}

\begin{theorem}\label{thm:optimal}
All pairs in \eqref{eq:range} can be realized as in
Theorem~\ref{thm:pairs} on one Jacobian of dimension $O_L(M)$.
There is a single number field $K$ of degree $D_*$ containing a
splitting field of degree $D$ for each corresponding torsor.
The degree of $K$ is minimal among all choices of a common
splitting field for these pairs.

For $D\mid D_*$ and $N=\gcd(D,L)$ the degree-$D$ fields $K_D$
can be chosen so that
\[
 K_D\cap K_{D'}=K_{\gcd(D,D')},\qquad
 K_D K_{D'}=K_{\lcm(D,D')}.
\]
\end{theorem}

The linear order of growth in $M$ cannot be improved for fixed
$L$. For a prime $p\mid L$, the range includes $(p,p^M)$, so
\eqref{eq:necessary} gives $g\ge M/2$.

\subsection{A lattice of fields for all multiples}
The three theorems share a single construction. Index the torsors
by arrays $\lambda$, with one partition at each prime $p\mid L$
satisfying
\[
 A_p\ge\lambda_{p,0}\ge\lambda_{p,1}\ge\cdots\ge\lambda_{p,M}\ge0,
 \qquad \lambda_{p,M}<A_p .
\]
Use the coordinatewise order, with $\wedge$ and $\vee$ denoting
minimum and maximum. Put
\[
 \lambda[k]_{p,i}=\max\{\lambda_{p,i}-v_p(k),0\},
 \qquad d(\lambda)=\prod_{p\mid L}p^{\sum_i\lambda_{p,i}} .
\]
The largest array has $d(\lambda)=D_*$.

\begin{theorem}[All multiples on one Jacobian]\label{thm:profiles}
There is a smooth projective geometrically connected pointed curve
over $\QQ$ whose Jacobian $J$ is geometrically simple of dimension
$g=O_L(M)$ with geometric endomorphism ring $\ZZ$. For this $J$
there is a number field $K$ of degree $D_*$ as in
\eqref{eq:optimal} with the following simultaneous properties.

For every array $\lambda$ there are a $J$-torsor $T_\lambda$
and a subfield $K_\lambda\subseteq K$ of degree $d(\lambda)$.
Writing $kT_\lambda$ for the torsor of class $k[T_\lambda]$,
one has
\begin{equation}\label{eq:profiles}
 \boxed{\quad
  \operatorname{per} T_\lambda=\prod_{p\mid L}p^{\lambda_{p,0}},
  \qquad
  \ind(kT_\lambda)=[K_{\lambda[k]}:\QQ]=d(\lambda[k])
                  \quad(k\ge1).\quad}
\end{equation}
In each case $kT_\lambda$ has a point over $K_{\lambda[k]}$.
The fields form a copy of the entire ordered set of arrays, with
\[
 K_\lambda\cap K_\mu=K_{\lambda\wedge\mu},\qquad
 K_\lambda K_\mu=K_{\lambda\vee\mu}.
\]
More generally let $X=\prod_h k_hT_{\lambda_h}$ be any
nonempty finite product, write $\nu=\bigvee_h\lambda_h[k_h]$,
and let $\mu$ be any array. Then
\begin{equation}\label{eq:relativeprofiles}
  \ind(X_{K_\mu})=\min_{F/K_\mu,\ X(F)\ne\varnothing}
       [F:K_\mu]=\frac{d(\mu\vee\nu)}{d(\mu)} .
\end{equation}
The minimum is attained by $K_{\mu\vee\nu}$. Thus the degrees
of finite extensions of $K_\mu$ giving points are precisely the
positive multiples of the displayed integer.

The Jacobian has good reduction at every $p\mid L$.
At each place $w$ of $K_\mu$ above such a prime, put
$F=(K_\mu)_w$ and $R=d(\mu\vee\nu)/d(\mu)$. Then
\begin{equation}\label{eq:local}
 e(F/\QQ_p)=p^{v_p(d(\mu))},\qquad
 \ind X_F=\min_{D/F,\ X(D)\ne\varnothing} [D:F]=p^{v_p(R)}.
\end{equation}
The local minimum divides the ramification index of every
splitting extension and is attained by a totally ramified one.
\end{theorem}

\begin{proof}[Deductions of Theorems~\ref{thm:pairs} and \ref{thm:optimal}]
For a pair in \eqref{eq:range} and $p\mid N$ write
$a=v_p(N)$ and $v_p(D)=am+s$ with $0\le s<a$.
Use $m$ entries equal to $a$, followed by $s$ and then zeros.
These are admissible rows since $1\le m\le M$ and $s<A_p$.
Take all remaining rows to be zero. Theorem~\ref{thm:profiles} gives
the required period and point degree. A point over an extension
whose degree equals the index must have that extension as its
residue field. The pair $(L,D_*)$ lies in the range, so every
common splitting field has degree divisible by $D_*$.

For $D\mid D_*$ and $N=\gcd(D,L)$ these rows distribute
$v_p(D)$ units from left to right, with capacity $A_p$ in each
position except for the last, whose capacity is $A_p-1$.
Consequently gcd and lcm correspond to the two lattice operations.
This proves Theorem~\ref{thm:optimal}. Any finite list in
Theorem~\ref{thm:pairs} fits into some range \eqref{eq:range},
and necessity follows from \eqref{eq:necessary}.
\end{proof}

\Needspace{13\baselineskip}
\begin{example}\label{ex:two}
Take $L=8$, $M=2$ and rows $\lambda=(3,3,0)$ and
$\mu=(3,2,1)$. Both torsors have period eight and index $64$.
Their doubles distinguish them. The table gives the least
splitting degrees over $\QQ$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Multiplier $k$ & $1$ & $2$ & $4$ & $8$\\
\midrule
$kT_\lambda$ &64&16&4&1\\
$kT_\mu$     &64& 8&2&1\\
$kT_\lambda\times kT_\mu$ &128&16&4&1\\
\bottomrule
\end{tabular}
\end{center}
The join is $(3,3,1)$ and the meet is $(3,2,0)$. Accordingly the
two degree-$64$ fields intersect in degree $32$ and generate a
degree-$128$ field. Over either one, a further quadratic extension
is necessary and sufficient to split both torsors.
\end{example}

\begin{corollary}[Prescribed convex sequences]\label{cor:convex}
For each $p$ in a nonempty finite set of primes, fix an integer
$a_p\ge1$ and a sequence of integers
\[
    d_{p,0}>d_{p,1}>\cdots>d_{p,a_p}=0
\]
whose successive drops $d_{p,j}-d_{p,j+1}$ are nonincreasing.
There is a torsor $T$ under a geometrically simple Jacobian
over $\QQ$ of period $\prod_p p^{a_p}$ with
$v_p(\ind(p^jT))=d_{p,j}$ for all the prescribed indices.
All these indices are attained as point degrees.
\end{corollary}
\begin{proof}
Use $L=\prod_p p^{a_p}$ and $M$ at least the largest first
drop. Choose the partition in row $p$ so that exactly
$d_{p,j}-d_{p,j+1}$ entries exceed $j$ for $0\le j<a_p$.
The assumptions give such a partition with largest part $a_p$.
Padding by zeros gives the required array. Summing the drops from $j$ onward and using
\eqref{eq:profiles} gives the required index valuation.
\end{proof}

\subsection{Outline}
Lang and Tate \cite[p.~678]{LangTate} already compute periods
and indices as exponents and orders of finite images in a setting
where the classes are homomorphisms. Gerritzen's work on
analytically uniformized abelian varieties provides another
such description, as explained in \cite[\S3.1]{ClarkA}. Here the linear action on
the finite group matters. It accounts for the difference between
ordinary and Galois splitting degrees. The main construction
realizes the necessary actions, inertia images and torsion points
together over $\QQ$.

For each $p\mid L$ we construct a finite Galois module with a
family of quotients indexed by the rows of the arrays. A global
cocycle has full inertia image at $p$, simultaneously on all
these quotients. A second construction marks torsion points on
a Jacobian so that each quotient embeds in the marked subgroup,
even after reduction at $p$. Inertia then supplies a lower bound
on the local ramification of any splitting field. The twisted
finite modules supply fields of precisely the required degrees.
The quotient maps are made before the embeddings in the Jacobian.
In particular they need not be induced by endomorphisms of $J$.

\section{Galois modules with prescribed inertia}
\label{sec:inert}
Write $G_F$ for the absolute Galois group of a field $F$,
and fix embeddings at the places in use. We always use continuous
cohomology. Set $G_{\QQ_p}\subseteq G_{\QQ}$ via these choices and
write $I_p$ for inertia. We use arithmetic Frobenius.
\Needspace{14\baselineskip}
\subsection{A localization criterion}
For a finite Galois module $U$ let $U^*=\operatorname{Hom}(U,\overline{\QQ}^{\,\times})$
be its Cartier dual. Let $S$ be the set of primes dividing $L$.
We use the following form of Poitou--Tate duality twice.

\begin{lemma}\label{lem:dual}
A tuple in $\prod_{\ell\in S}H^1(\QQ_\ell,U)$ comes from
$H^1(\QQ,U)$ if and only if the sum of its local pairings with
each class in
\[
  \mathcal D_S(U^*)=\ker\Bigl(H^1(\QQ,U^*)\longrightarrow
                         \prod_{v\notin S}H^1(\QQ_v,U^*)\Bigr)
\]
vanishes. For any finite Galois splitting field of $U^*$, each
such dual class is inflated from a class on its Galois group
which restricts to zero on every cyclic subgroup.
\end{lemma}
\begin{proof}
By local duality, a character annihilating the localization
image is represented by a tuple of dual classes at $S$.
Extend the tuple by zero at all other places, including infinity.
Poitou--Tate exactness with \emph{all} places allowed identifies
such tuples with localizations of classes in $\mathcal D_S(U^*)$.
Taking the annihilator again in the finite product gives the
criterion. See \cite[Chapter~I, Theorem~4.10]{MilneADT} and
\cite[Proposition~2.5 and Lemma~2.6]{DLN}.
For the last assertion, choose a finite Galois quotient carrying
the cocycle and mapping onto the indicated group. Every conjugacy
class is represented by a Frobenius outside $S$ at a prime
unramified in this quotient. Local triviality therefore makes
the cocycle a coboundary on every cyclic subgroup. On the kernel
of the map the action is trivial, so the cocycle vanishes there.
It descends, and evaluating at a lift of any generator gives
the same cyclic restriction property downstairs.
\end{proof}

\subsection{Long Frobenius orbits}

For $p\mid L$ put $A=A_p=v_p(L)$ and take $r=p^h$ the least
power of $p$ at least $\max(16,p^A M)$. Throughout the
construction these parameters depend on $p$.
In particular $r=O_L(M)$.

\begin{lemma}\label{lem:orbits}
There is a Galois extension $E/\QQ$ unramified at the primes
of $L$ with every such prime having residue degree $r$.
For odd $p$ one can take it cyclic of degree $r$. For $p=2$
one can take it dihedral of degree $2r$, with the Frobenius
elements in the rotation subgroup.
\end{lemma}
\begin{proof}
We work with a cyclic module that admits a quadratic twist. For odd $p$ set $\chi=1$.
For $p=2$ choose distinct primes $q,q'$ outside $S$, each
congruent to $5$ modulo $8$ and to $1$ modulo every odd prime
in $S$. These congruences are compatible, so Dirichlet's theorem
applies. Take $\chi$ to be the quadratic character of
$\QQ(\sqrt{qq'})$. Since $qq'\equiv1\bmod 8$, and $qq'$ is a
square at every odd prime of $S$, the character is locally
trivial throughout $S$.

Let $U=\ZZ/r\ZZ$ with action through $\chi$. On its dual the
action is through $\chi\kappa_r$, where $\kappa_r$ is the
cyclotomic character modulo $r$. We claim that
$\mathcal D_S(U^*)=0$. By Lemma~\ref{lem:dual} a class in this
group descends to $H=\operatorname{im}(\chi\kappa_r)$. For
odd $p$, $H$ is cyclic, which proves the claim. For $p=2$,
inertia at $q$ maps onto $\{1,-1\}$ and an arithmetic Frobenius
lift maps to $\pm q$. Since $v_2(q^{2^j}-1)=j+2$ for $j\ge0$,
$q$ generates the units congruent to $1$ modulo $4$ in
$\ZZ/2^h\ZZ$. Thus $G_{\QQ_q}$ maps onto $H$. As $q\notin S$,
the inflated class is a coboundary there, hence already a
coboundary on $H$.

At every $\ell\in S$ prescribe the unramified homomorphism
sending Frobenius to $1\in U$. These define local classes because
$\chi$ is trivial there. By the lemma they lift simultaneously
to a cocycle $a$. The homomorphism
\[
 G_{\QQ}\longrightarrow (\ZZ/r\ZZ)\rtimes\operatorname{im}\chi,
 \qquad \gamma\longmapsto(a(\gamma),\chi(\gamma))
\]
is onto since it contains a generator of the first factor and
surjects onto the second. Its kernel fixes the required field.
\end{proof}

\subsection{Quotients indexed by partitions}

Fix $p$ and $E$ as above. Denote by $\sigma$ a Frobenius at
$p$ and at two choose a reflection $\tau$ so
$\tau\sigma\tau=\sigma^{-1}$. Write $\epsilon=1$ for odd $p$
and $\epsilon=2$ for $p=2$. Put
\[
 R_0=\ZZ_p[t]/(t^{M+1}),\qquad
 I=(\epsilon,t)\subset R_0,\qquad
 V=I/(p^A I+p^{A-1}\ZZ_p t^M).
\]
In the $\ZZ_p$-basis $e_0=\epsilon$, $e_j=t^j$ for $1\le j\le M$
of $I$, the images have orders $p^A$ for $j<M$ and $p^{A-1}$
for $j=M$. The quotient is taken in the ideal itself.
In particular $e_0$ has full order at two.
Let $\sigma$ act by
multiplication by $1+t$, and at two let $\tau$ act by the
substitution $1+t\mapsto(1+t)^{-1}$. These actions preserve
the relations, and $\sigma^r=1$ since
$v_p\binom{r}{j}\ge h-v_p(j)\ge A$ for $1\le j\le M$.
This defines a module for $G=\Gal(E/\QQ)$.

Write $V_p=V$. For an array $\lambda$ let $V_{p,\lambda}$
be the quotient in which $e_i$ is given order $p^{\lambda_{p,i}}$.
Each group element sends $e_i$ into the span of the $e_j$ for
$j\ge i$, so decreasing orders ensure stability of the kernel.
Put
\[
     H_{\rm max}=\prod_{p\mid L} V_p,\qquad
     H_\lambda=\prod_{p\mid L} V_{p,\lambda}.
\]
The kernels of the projections $H_{\rm max}\to H_\lambda$ are
coordinate subgroups, and $|H_\lambda|=d(\lambda)$.
If $A=1$, only the final generator $e_M$ is lost in $V$.

\subsection{Globalization}
The modules $V_p$ are unramified at all primes dividing $L$.
We prescribe a class at $p$ and suppress the other local
components. The choice of the value on a Frobenius lift will
be important for duality at two. As above write $V=V_p$.

\begin{lemma}\label{lem:global}
There is a cocycle $G_{\QQ}\to V$ whose restriction to
inertia at $p$ is onto and whose class at every other prime
of $S$ is zero. In particular it vanishes on inertia at all
those primes.
\end{lemma}
\begin{proof}
Let $F$ now be the completion of $E$ at the chosen prime,
unramified of degree $r$ over $\QQ_p$.
By local reciprocity \cite[Chapter~I, \S1]{MilneLocal}, inertia maps onto $\mathcal O_F^\times$
compatibly with Frobenius. Here $I_p=I_F$ since $F/\QQ_p$ is
unramified. Restrict the abelianization map of $G_F$ to this
inertia group and identify its image by reciprocity. Conjugation by an arithmetic Frobenius
lift corresponds to the action of $\sigma$ on these units.
The image of $u\mapsto\log(u)/p$
is $\mathcal O_F$ at odd $p$, and at two it is
\[
       \{z\in\mathcal O_F:
                 \operatorname{Tr}_{\FF_{2^r}/\FF_2}(\bar z)=0\}.
\]
We use the logarithm that kills Teichm\"uller units. At two it
maps $1+4\mathcal O_F$ onto $4\mathcal O_F$, and
$\log(1+2z)/2\equiv z-z^2\pmod2$. The image of the latter
residue map has codimension one since the kernel is $\FF_2$,
and lies in the kernel of the trace, hence equals it.
A lift of a residue normal basis generator identifies
$\mathcal O_F$ with $\ZZ_p[\langle\sigma\rangle]$.
The logarithm image corresponds to the ideal
$(\epsilon,\sigma-1)$, since the normal generator has nonzero
residue trace. Sending $\sigma-1$ to $t$ maps this ideal onto
$V$. More precisely, first evaluate polynomials in $\sigma-1$
in the truncated ideal and then take the indicated coordinate
quotient. In $R_0$ the binomial estimate gives
$(1+t)^r-1\in p^AtR_0\subseteq p^AI$, so the group ring
relation and its multiples map to zero. This gives a surjective
Frobenius-equivariant
homomorphism on inertia.

Choose a lift of Frobenius acting trivially on all $p$-power
roots of unity, possible by total ramification of the local cyclotomic tower. It splits the
unramified quotient $\widehat{\ZZ}$, so assigning zero to
the lift extends the homomorphism to a local cocycle $z$.
Its projection to the coinvariants
$W=V/(\sigma-1)V$ is a character factoring through the local
$p$-power cyclotomic extension. Indeed local reciprocity
identifies $\ZZ_p^\times$ with the Galois group of this extension,
and the chosen lift has trivial cyclotomic image. More explicitly,
the inertia image in $G_{\QQ_p}^{\rm ab}$ maps isomorphically
to the cyclotomic group. Inertia and the lift topologically
generate $G_{\QQ_p}$.

We prescribe $[z]$ at $p$ and zero at each $\ell\in S$
different from $p$. Use Lemma~\ref{lem:dual} with $U=V$,
writing $V^*=\operatorname{Hom}(V,\mu_{p^A})$ additively.
Every class in $\mathcal D_S(V^*)$ is inflated from a cocycle
$c$ on
\[
       G\times\Delta,\qquad
       \Delta=\Gal(\QQ(\mu_{p^A})/\QQ),
\]
restricting to a coboundary on each cyclic subgroup. The product
description holds since $E$ is unramified at $p$ and the
cyclotomic extension is totally ramified there.
Subtract a coboundary so that $c(\sigma)=0$.

For odd $p$ this already makes $c$ zero on $G$. At two the
relation $\tau\sigma=\sigma^{-1}\tau$ gives
$c(\tau)\in (V^*)^\sigma=W^*$. The coinvariants are generated
by $e_0$ and $e_1$, the latter of order at most two, since
$(\sigma-1)e_0=2e_1$ and $(\sigma-1)e_j=e_{j+1}$ for
$1\le j<M$. A coboundary evaluated at an element of $G$
annihilates its fixed vectors. Hence $c(\tau)$ kills $e_0$.
Also $c(\sigma\tau)=c(\tau)$ kills $e_0+e_1$, fixed by
$\sigma\tau$ since this vector represents $2+t$.
This proves $c|_G=0$ in both cases.

The whole group $G$ acts trivially on $W$. At two the reflection
fixes $e_0$ and negates $e_1$ modulo higher terms, which does
not change its class of order at most two. For $g\in G$ and
$d\in\Delta$ we have $g c(d)=c(gd)=c(dg)=c(d)$. Hence $c$
comes from a cocycle on $\Delta$ with values in
$(V^*)^G=W^*$.
As a class with values in $W^*$ this cocycle is trivial at
the real place. To check this, let $\delta\in\Delta$ be
inversion. If $\delta=1$ there is nothing to prove. Otherwise,
since $c(\delta)$ is a coboundary on the cyclic
subgroup it generates, its value on $e_0$ is divisible by two
in $\mu_{p^A}$. At two its value on $e_1$ is zero. Indeed
$c(\sigma\tau\delta)=c(\delta)$, and $\sigma\tau$ negates
$e_1$ exactly. For $g=\sigma\tau\delta$ and $f\in V^*$ we therefore have
$((g-1)f)(e_1)=-f(-e_1)-f(e_1)=0$.
These tests suffice since $W$ is the direct sum of the full
cyclic group on $e_0$ and, only at two, a group of order at
most two on $e_1$. Thus $c(\delta)\in 2W^*=(\delta-1)W^*$
when $\delta\ne1$, as required.

The projection of $z$ to $W$ is the restriction of a global
cyclotomic character with values in $W$, since the local and
global $p$-power cyclotomic Galois groups coincide. Its pairing
with the $W^*$-valued class just constructed vanishes away
from $p$. Both are unramified at all other finite places and
the latter class vanishes at infinity. Reciprocity therefore
gives zero at $p$ as well. By functoriality this is the desired
pairing with $z$. Lemma~\ref{lem:dual} now gives a global class with
the prescribed localizations. Since inertia acts trivially on
$V$ at every prime of $S$, every representative has precisely
the prescribed restrictions to inertia.
\end{proof}

\begin{remark}\label{rem:wang}
At two, specifying inertia alone does not guarantee that an
arbitrary extension of the inertia map will globalize. Suppose
$A\ge3$ and put $n=2^A$. The $e_0$ coordinate gives a trivial
quotient $\ZZ/n\ZZ$ of $V$. Change the local cocycle by the
unramified cocycle taking the chosen Frobenius lift to $e_0$.
Such a cocycle exists since the affine transformation with linear
part $\sigma$ and translation $e_0$ has finite order.
If both local classes globalized, their difference would project
to a global character whose restriction at two is unramified
and sends Frobenius to $1$.

To see the obstruction, $2^{n/2}$ is an $n$th power at every
place except two. At odd primes $\ell\equiv\pm1\bmod8$, use
$\sqrt 2$. At the remaining odd primes $v_2(\ell-1)\le2$,
so the assertion follows first in $\FF_\ell^\times$ and then
by Hensel's lemma. It also holds over $\mathbb R$.
Global reciprocity applied to $2^{n/2}$ would force its local
character value at two to vanish, whereas it is $n/2$ in
$\ZZ/n\ZZ$. This is the Grunwald--Wang obstruction
\cite[Chapter~VIII, \S2]{MilneLocal}.
\end{remark}

\section{One Jacobian with many marked torsion points}
\label{sec:mon}
We need permutation modules of torsion points on a Jacobian over
$\QQ$ which survive reduction at the primes dividing $L$.
A cover of $\mathbb P^1$ supplies them through its totally ramified
fibres. We first vary the cover with these fibres held fixed.

\Needspace{12\baselineskip}
\subsection{Monodromy with prescribed branch values}
Raynaud's embedding theorem, as stated in
\cite[Chapter~III, Appendix~A, Theorem~A.6]{MilneADT}, embeds
a finite flat group scheme over a Noetherian base, locally for
the Zariski topology, in a projective abelian scheme.
Here we require one Jacobian with geometric endomorphism ring
$\ZZ$, a genus bound and control at several primes.

We use spectral curves over $\mathbb P^1$. For related
Picard--Lefschetz methods in Hitchin fibrations see
\cite{Baraglia}. For a parabolic Hitchin system on a curve of
genus at least two, Alfaya and G\'omez
\cite[Proposition~4.1]{Alfaya} distinguish components of the
discriminant over the marked points from the remaining locus.
We work out the decomposition over $\mathbb P^1$ and compute
the smoothing order along the marked components.
In this subsection
$N$ denotes the covering degree.

\begin{lemma}\label{lem:monodromy}
Let $K$ be a number field, $N\ge3$ an integer and
$H$ a squarefree homogeneous form of degree $h\ge1$ on
$\mathbb P^1_K$. Take $d\ge h+4$. In the total space of
$\mathcal O_{\mathbb P^1}(d)$, with fibre variable $y$, consider
\begin{equation}\label{eq:monodromy}
  y^N+H\sum_{j=0}^{N-1} B_j y^j=0,\qquad
  B_j\in H^0(\mathbb P^1,\mathcal O((N-j)d-h)).
\end{equation}
The smooth members are geometrically connected curves of genus
$g=(N-1)(Nd/2-1)$, totally ramified over each zero of $H$.
The geometric monodromy on rational first homology is Zariski
dense in the symplectic group. For any finite nonempty set of
primes $\ell$ one can choose $B_j$ over $K$, subject to arbitrary
nonempty open conditions at finitely many places, so that the
Galois Lie algebra of the Jacobian contains
$\mathfrak{sp}_{2g}(\QQ_\ell)$ at all the chosen primes.
In particular one obtains geometric endomorphism ring $\ZZ$
and a geometrically simple Jacobian.
\end{lemma}

\begin{proof}
The polynomial is monic, so the family is finite flat of degree
$N$ over the line times the coefficient space. Over each zero
of $H$ the fibre is supported at just one point, hence a smooth
member is geometrically connected and the map totally ramified
there. The direct image of its structure sheaf has basis
$1,y,\ldots,y^{N-1}$ in local coordinates, giving the sum of
$\mathcal O(-jd)$ for $0\le j<N$. Euler characteristics give
the stated genus.

\emph{The components of the discriminant.}
Work over $\mathbb C$ in the affine coefficient space $S$.
Away from the zeros of $H$, singularity at a specified point
imposes three independent linear conditions on the coefficients,
namely vanishing of the equation and its first derivatives in
the two surface directions. Indeed $B_0$ controls value and
base derivative after the fibre derivative has been set by $B_1$.
The incidence is therefore an affine bundle over an irreducible
surface, of dimension $\dim S-1$. A general such singularity is
an ordinary node since arbitrary second jets are obtained from
$B_0,B_1,B_2$. There is generically no second singularity. At
distinct base points the first jets can be prescribed independently
by polynomial interpolation. For two distinct points of the same
fibre there cannot be two double roots when $N=3$. For $N\ge4$
the values and fibre derivatives at both points are independent
by cubic interpolation, and the base derivatives by linear
interpolation of the derivatives of the coefficients. Writing $s=\dim S$, the incidence of two
distinct singular points has dimension at most $s-2$ over distinct
base points and at most $s-3$ over a common base point. In fact
the six conditions leave respectively four and three parameters
for the two points. At a zero $a$ of $H$ the only condition for a
singularity is $B_0(a)=0$, independent of the incidence away
from $H$. Thus a dense open part of the first incidence has no
second singularity and maps one-to-one to its image. It follows
that the closure of the image of the
off-branch incidence is one irreducible hypersurface $\Delta$,
whose general point represents a single node. The only other
components are the hyperplanes $D_a$ defined by $B_0(a)=0$.
In particular the smooth locus $S^\circ$ is nonempty.

\emph{Local monodromy.}
At a general point of $\Delta$ a transverse disk smooths the
node to first order, since we can vary the value of the equation
at the node. At a general point of $D_a$ use a base parameter
$x$ at $a$ and a transverse parameter $t$ proportional to
$B_0(a)$. After local trivialization the equation has the form
\[
 f=y^N+x\bigl(t+xU(x,t)+yV(x,y,t)\bigr),\qquad
                     v=V(0,0,0)\ne0 .
\]
Its central quadratic form is nondegenerate. The unique nearby
critical point in the surface variables satisfies
$x=O(y^{N-1})$ from $f_y=0$ and $y=-t/v+O(t^2)$ from $f_x=0$.
At that point the parenthesis is $O(x)$, again by $f_x=0$.
Thus the critical value is
$y^N+O(y^{2N-2})=(-1/v)^Nt^N+O(t^{N+1})$, since $N\ge3$. By the holomorphic Morse lemma with parameters the
local smoothing is $uv'=t^N$ after absorbing a unit.
A turn of the smoothing parameter of a node twists the annulus
once about its core, since the two boundary coordinates are
related by their product being that parameter. The complement
of the annulus is trivial over the disk. Therefore the local
actions on homology are
\[
     z\longmapsto z\pm e\langle z,w\rangle w,\qquad
     e=1\ \text{on }\Delta,\quad e=N\ \text{on }D_a ,
\]
with $w$ the vanishing cycle transported to a common smooth
fibre, by the Dehn twist formula \cite[Proposition~6.3]{FarbMargalit}.

\emph{Span and connectedness.}
Consider the nonzero vanishing lines for all choices of paths to
these general points. The meridians, including those with trivial
homological action, generate $\pi_1(S^\circ)$ since a loop bounds a disk in $S$ which can
be made transverse to the smooth parts and disjoint from the
exceptional sets of complex codimension at least two. Their
vanishing lines span the first homology. Indeed, the orthogonal
complement of the span is the fixed space. The total space of
the smooth family is rational, as over the open surface $H\ne0$
the incidence of a point on a member is an open subset of an affine bundle defined by one
independent linear condition, obtained by removing the singular
members. This open part is
dense since the remaining points form sections over $S^\circ$.
Consequently a smooth projective compactification has zero rational
first cohomology. Deligne's global invariant cycle theorem
\cite[Theorem~4.1.1(ii)]{DeligneFixed} and duality give
the asserted vanishing of the fixed space.

Join two lines when their pairing is nonzero. The spans of
the connected components are mutually orthogonal and, because
they span the whole space, are nondegenerate direct summands.
Each is preserved by every generating transvection. The nonzero
lines from $\Delta$, if any, belong to a single component,
since the meridians of this irreducible hypersurface are
conjugate. On a component containing none of these lines the
representation would factor through
$\pi_1(S\setminus\bigcup_a D_a)$ by filling in $\Delta$.
Indeed the kernel is normally generated by its meridians,
by the same transverse disk argument. The linear functionals
$B_0\mapsto B_0(a)$ are independent by interpolation, so this
last fundamental group is abelian. Commuting nontrivial
transvections have orthogonal directions, as one sees by
preservation of each other's image lines after subtracting
the identity. Such directions cannot span this nonzero
nondegenerate summand. This proves connectedness.

Take a finite connected collection of lines that spans, by
connecting a basis by finitely many paths in the graph. The
Zariski closure contains the one-parameter transvection subgroup
of each line by taking integer powers.

For each direction $v$ write $N_v(z)=\langle z,v\rangle v$
and put $S_{u,v}(z)=\langle z,u\rangle v+\langle z,v\rangle u$.
Identifying the symplectic Lie algebra with symmetric tensors,
the bracket of $N_u,N_v$ is, up to sign, $\langle u,v\rangle S_{u,v}$.
The bracket of $S_{u,v}$ with $N_w$ is, up to sign,
$\langle v,w\rangle S_{u,w}+\langle u,w\rangle S_{v,w}$.
The first formula gives all adjacent pairs. The second gives all
remaining pairs by induction on path length, since the last edge
has nonzero pairing. As the directions span, these elements
generate the full symplectic Lie algebra.

\emph{Specialization.}
For each chosen $\ell$, comparison for finite \etale{} covers
identifies the topological monodromies with elements in the
geometric $\ell$-adic image on the Tate module of the Jacobian,
in suitable bases. For every selected transvection $1+c_v N_v$
take its $\ell^2$th power $h_v^0=1+\ell^2 c_v N_v$.
The logarithms are $\ell^2c_v N_v$. Choose bracket words in them
giving a basis of $\mathfrak{sp}_{2g}(\QQ_\ell)$, all of length
at least two. Indeed such words span the derived algebra,
which is the full symplectic Lie algebra by perfectness.

Choose $a_\ell\ge2$ such that replacing the $h_v^0$ by arbitrary
lifts of the same reductions modulo $\ell^{a_\ell}$ preserves
the linear independence of these words in their logarithms.
In matrix coordinates, a nonzero maximal minor for the words
remains nonzero by continuity of the logarithm on the identity
congruence subgroup of level $\ell^2$, also at two. Apply
Hilbert irreducibility with weak approximation
\cite[Proposition~3.3.1 and Theorem~3.5.3]{SerreTopics} to the connected Galois cover of
$S^\circ$ defined by the joint arithmetic image at these finite
levels. The points where the image drops lie in a thin set.
This set can be avoided by open conditions at extra places
disjoint from the prescribed ones. Weak approximation on the
coefficient space then supplies the desired $K$-point. Only
connectedness over $K$ of the finite cover is needed. Tate bases are
identified by transport along geometric paths.

For each prime choose the indicated lifts in the specialized
Galois image. Its Lie algebra contains their logarithms, by
differentiating $h_v^z=\exp(z\log h_v)$ at $z=0$ using density
of the integers in $\ZZ_\ell$. Every bracket of length at least
two lies in the symplectic Lie algebra, because the Galois image
acts by similitudes. Independence gives the asserted containment.
A geometric endomorphism of the Jacobian commutes on its Tate
module with an open subgroup of this image, hence with the Lie
algebra. The centralizer of the standard symplectic representation
is scalar. Fix a complex embedding. Under comparison
$T_\ell J=H_1(J(\mathbb C),\ZZ)\otimes\ZZ_\ell$, the integral
matrix of the endomorphism is thus scalar over $\QQ_\ell$ and
hence an integer scalar. The action on the integral lattice of a
complex torus is faithful. This proves the endomorphism assertion,
and geometric simplicity follows by Poincar\'e reducibility.
\end{proof}

\subsection{Embedding the quotients}
\begin{lemma}\label{lem:embed}
There is a pointed smooth projective geometrically connected
curve $C/\QQ$ of genus $O_L(M)$ whose Jacobian $J$ has geometric
endomorphism ring $\ZZ$ and good reduction at each $p\mid L$.
For every array $\lambda$ there is a Galois-equivariant injection
$\iota_\lambda:H_\lambda\to J(\overline{\QQ})$ whose restriction
to $V_{p,\lambda}$ remains injective after reduction at $p$.
\end{lemma}

\begin{proof}
For $p\mid L$ write $E=E_p$ for the field in
Lemma~\ref{lem:orbits}, $r=r_p$ for its specified residue
degree, $A=A_p$ and $R=\ZZ/p^A$. Let $G=\Gal(E/\QQ)$.
We first embed $V_{p,\lambda}$ into $A+1$ copies of the regular
permutation module $\operatorname{Map}(G,R)$.
For a coordinate of order $p^b$ use the functional $f_i$ sending
its coefficient to $p^{A-b}$ times that coefficient in $R$.
Use the functional on $e_0$ and those on the final entries of each
nonzero constant block of the partition, omitting repetitions
and zero coordinates. For each such $f$ the required map is
\[
                  v\longmapsto (g\longmapsto f(g^{-1}v)).
\]
It is equivariant for left translation. For $j\ge2$ in a block with
$\lambda_{p,j}=\lambda_{p,j-1}>0$ we have
$f_j\circ\sigma-f_j=f_{j-1}$. Consequently each chosen end
functional recovers all coordinates in its block down to index
one, or to its first index if larger. We have the coordinate
on $e_0$ separately, so no division by two is needed. The combined
map is therefore injective.

For each $p$, choose $A_p+1$ generators of $E_p$ whose minimal
polynomials have separable, pairwise coprime reductions of full
degree at every $\ell\mid L$. Indeed at every such $\ell$ there
are at most two places of $E_p$, each of residue degree $r_p$.
Take residues generating the residue fields with distinct minimal
polynomials for every place and every generator. Over the field
of size $q=\ell$ at most $\sum_{i=1}^{\lfloor r/2\rfloor}q^i$
elements of the degree-$r$ extension fail to generate it.
There are enough polynomials since $r\ge16$, $A\le\log_2 r$ and
\[
            (2^r-2^{\lfloor r/2\rfloor+1})/r>2(1+\log_2 r).
\]
The lower bound obtained by replacing $2$ by $q$ on the left
is increasing for $q\ge2$. Weak approximation realizes the
chosen residues. The conjugates then all have distinct residues
for each generator, proving primitivity. Different primes $p$
give different residue degrees $r_p$, so their polynomials
introduce no additional collisions.

Mark the conjugates of all chosen generators on the line
together with $c=-1$ and infinity. Take $H$ to be the product
of the homogenized minimal polynomials and the two linear
factors. All reductions at primes of $L$ are squarefree, since
the residue degrees $r_p$ exceed one. In
Lemma~\ref{lem:monodromy} take
\[
 N=2L,\qquad d=6+2\sum_{p\mid L}(A_p+1)r_p.
\]
Then $d\ge\deg H+4$. At each $p\mid L$ choose the coefficients
modulo $p$ to give
\[
                         y^N+HQ(y+R_0)=0,
\]
with $Q,R_0$ irreducible homogeneous forms of degrees
$(N-1)d-\deg H$ and $d$. These degrees are distinct and exceed
$\deg H$. The fibre derivative is $HQ$. Over its zeros one has
$y=0$ and the base derivative is nonzero by squarefreeness
and the choice of $R_0$. The calculation holds in the chart
at infinity as well. This gives smooth reduction and a separable
map to the line. Use these congruence conditions and the primes
dividing $L$ in the lemma. The resulting curve has genus
$(2L-1)(Ld-1)=O_L(M)$, and the unique point above infinity
is rational. More explicitly, the integral monic equation gives a
finite flat cover of $\mathbb P^1_{\ZZ_p}$. The structure map to
$\operatorname{Spec}\ZZ_p$ is proper, flat and of finite presentation.
Its fibres are smooth and geometrically connected, so this
structure map is smooth. The relative $\operatorname{Pic}^0$
is an abelian scheme and formation of the Jacobian commutes with
reduction \cite[\S8 and the proof of Corollary~12.3]{MilneJac}. The marked
point differences specialize to the corresponding differences
on the special fibre after unramified base change.

For branch-point torsion on cyclic superelliptic covers compare
\cite[Proposition~1]{Wawrow}. Here we need the full orders to
survive in residue characteristic $p$.
For each conjugate $z$ coming from $E_p$ let $W_z$ be the
unique point above $z$, and similarly define $W_c$. Put
\[
                  P_z=(N/p^A)[W_z-W_c]\in J[p^A].
\]
On both geometric fibres the divisor of
$(x-z)/(x+1)$, using the corresponding residue in the special
fibre, is $N(W_z-W_c)$ by total ramification. In particular
$p^A P_z=0$. The
classes for this prime remain independent over $R$ after
reduction at $p$. Indeed a relation among the reductions of $p^{A-1}P_z$ with
coefficients $0\le u_z<p$ would give a function whose $p$th
power equals, up to a constant,
\[
                   \prod_z\Bigl(\frac{x-\bar z}{x+1}\Bigr)^{u_z}
\]
on the geometric special fibre. In fact the relation gives a
principal divisor $\sum_z u_z(N/p)(W_{\bar z}-W_{\bar c})$,
and multiplying it by $p$ gives the divisor of the display.
If some $u_z$ is nonzero the
displayed function cannot be a $p$th power on the line by its
valuations. It cannot become one in a separable extension.
This proves independence on the subgroup of order-$p$ elements,
which rules out any nonzero kernel. Each orbit of conjugates
is a regular $G$-set. The corresponding $P_z$ thus supply
all the permutation modules above, with injective reduction.
Combining the embeddings for distinct primes gives
$\iota_\lambda$.
\end{proof}

\section{Twisting, point degrees and products}

\subsection{Splitting over a local field}
The following calculation isolates the role of normality. For
comparison, a kernel defined by reducing a cocycle also occurs
over a separably closed residue field in
\cite[Proposition~3.5]{Zimmermann}.

\begin{lemma}\label{lem:local}
Let $F$ be a finite extension of $\QQ_p$, let $Y/F$ be an abelian
variety with good reduction, and let $B\subset Y(\overline F)$
be a finite unramified Galois submodule. Let $T$ have cocycle
$u:G_F\to B$, and suppose reduction is injective on
$C=u(I_F)$. Let $s$ be the order of arithmetic Frobenius on $C$,
with $s=1$ for $C=0$. Then
\begin{equation}\label{eq:indices}
  \operatorname{per}T=\exp C,\qquad
  \ind T=|C|,\qquad
  \ind_{\rm G}T=|C|s .
\end{equation}
Every finite splitting extension has ramification index divisible by
$|C|$. Every Galois splitting extension has residue degree
divisible by $s$. For each integer $a\ge1$ there is a splitting
extension with ramification index $|C|$ and residue degree $a$,
Galois if $s\mid a$. An abelian splitting field exists exactly
when $s=1$.
\end{lemma}

\begin{proof}
Inertia acts trivially on $B$. Thus $u|_{I_F}$ is a homomorphism
and $u(\gamma i\gamma^{-1})=\gamma u(i)$ for $i\in I_F$.
In particular $C$ is stable and $H=\ker(u|_{I_F})$ is normal
in $G_F$. For every finite $D/F$ inside $\overline F$ we have
\begin{equation}\label{eq:point}
           T(D)\ne\varnothing\quad\Longleftrightarrow\quad I_D\subset H.
\end{equation}
Indeed a coboundary in $Y$ restricted to $I_D$ reduces to zero
by properness and the trivial action on the geometric special
fibre. Injectivity on $C$ gives necessity. Conversely, vanishing
on $I_D$ makes the class unramified. For good reduction the
unramified subgroup of $H^1(D,Y)$ vanishes
\cite[Remark~2.3]{Biswas}. In this setting one can see it directly.
The cocycle descends to a finite unramified extension splitting
the action and killing the cocycle on restriction. Its translation
values extend to sections of the abelian scheme. Twisting over the
ring of integers by this finite \etale{} descent datum gives a
smooth torsor whose special fibre has a point by Lang's theorem
over the finite residue field. Hensel's lemma lifts that point.

Applying the criterion to $ku$ gives the period formula.
Moreover $|C|=[I_F:H]$ divides $[I_F:I_D]=e(D/F)$ whenever $D$
splits $T$. This uses $I_D=G_D\cap I_F$ and works without
normality. If $D/F$ is also Galois, then for $\gamma\in G_D$
and $i\in I_F$ the commutator $[\gamma,i]=\gamma i\gamma^{-1}i^{-1}$
lies in $I_D$. Hence
\[
             0=u([\gamma,i])=(\gamma-1)u(i).
\]
Thus $G_D$ acts trivially on $C$. Its image in
$G_F/I_F=\widehat{\ZZ}$ is $f(D/F)\widehat{\ZZ}$, whence
$s\mid f(D/F)$.
If $D/F$ is abelian the same commutator argument works for
every $\gamma\in G_F$, forcing $s=1$.

Finally a Frobenius lift splits the procyclic unramified quotient,
giving
\[
                   G_F/H\simeq C\rtimes\widehat{\ZZ}.
\]
The preimage of $\{0\}\rtimes a\widehat{\ZZ}$ meets inertia in
$H$ and projects onto $a\widehat{\ZZ}$. Its fixed field has
$e=|C|$ and $f=a$ and splits $T$ by \eqref{eq:point}. Conjugating
by translations shows that the subgroup is normal exactly when
the $a$th Frobenius power fixes every element of $C$, that is,
when $s\mid a$. In particular, for $s=a=1$ the quotient is abelian. Taking
$a=1$ and $a=s$ proves attainment and both index formulas.
\end{proof}

\subsection{Global point fields}
Let $H_{\rm max}$ and its quotients be as in
Section~\ref{sec:inert}. Combine the cocycles of
Lemma~\ref{lem:global} into a single cocycle
$z:G_{\QQ}\to H_{\rm max}$. For every $p\mid L$ we have
$z(I_p)=V_p$ inside the product. Indeed all other components
vanish on $I_p$ by the simultaneous local conditions. For a Galois-equivariant quotient
$\pi:H_{\rm max}\to B$, let $B^z$ denote the finite \etale{}
scheme whose geometric set is $B$ with Galois action
\[
              b\longmapsto \gamma b+\pi z(\gamma)
                    \qquad(\gamma\in G_{\QQ}).
\]
Any map between these quotients commuting with the projections
induces a map of their twists. If $B$ embeds equivariantly in
the geometric points of an abelian variety, the same construction
on the variety by translation embeds $B^z$ into the torsor of
the image cocycle.

\begin{lemma}\label{lem:inertia}
Suppose $Y/\QQ$ is an abelian variety with good reduction at
all $p\mid L$, that $B$ embeds as a $G_{\QQ}$-submodule of
$Y(\overline{\QQ})$, and that reduction
at $p$ is injective on the primary part $B_p$ for every such $p$.
Let $T$ be the resulting torsor. Then
\[
              \operatorname{per}T=\exp(B),\qquad
              \ind T=|B|.
\]
The scheme $B^z$ is the spectrum of a field of degree $|B|$.
For every finite extension $F/\QQ_p$ with $T(F)\ne\varnothing$,
one has $|B_p|\mid e(F/\QQ_p)$.
\end{lemma}
\begin{proof}
At $p\mid L$ the module $B$ is unramified and $\pi z(I_p)=B_p$,
so Lemma~\ref{lem:local} gives the asserted ramification bound
and local period $\exp(B_p)$. The global period is therefore
divisible by $\exp(B)$, and the cocycle itself is killed by
$\exp(B)$.

For a number field giving a point, sum the local degrees above
$p$. Each is divisible by $|B_p|$, so its global degree is
divisible by $|B_p|$ for every $p$, hence by $|B|$. As $B^z$
has degree $|B|$ and lies in $T$, its closed points must
consist of a single point of degree $|B|$. This proves the
index assertion.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:profiles}]
Fix $J$ and the injections of Lemma~\ref{lem:embed}. Let
$T_\lambda$ be the torsor given by the cocycle projected to
$H_\lambda$ and embedded via $\iota_\lambda$. By
Lemma~\ref{lem:inertia}, the twisted scheme for the largest
array is the spectrum of a field $K$ of degree $D_*$. The
quotient schemes are spectra of fields $K_\lambda$ of degree
$d(\lambda)$, and the quotient maps identify each with a
subfield of $K$.

\emph{Multiples.}
For $kT_\lambda$ use the image $kH_\lambda$ under multiplication
by $k$, with the embedding induced by $\iota_\lambda$. Its
projection from $H_{\rm max}$ has exactly the same kernel as
the projection to $H_{\lambda[k]}$, by the coordinate orders.
The resulting isomorphism of quotients identifies their twisted
schemes, independently of the embedding chosen for
$T_{\lambda[k]}$. Applying Lemma~\ref{lem:inertia} gives
\eqref{eq:profiles}, the asserted point, and the local
ramification bound.

\emph{Fields.}
Put $U_\lambda=\ker(H_{\rm max}\to H_\lambda)$.
Over $\overline{\QQ}$ the algebra of $K$ identifies with the
functions on $H_{\rm max}$, and the algebra of $K_\lambda$
with the functions constant on cosets of $U_\lambda$, using
the same choice of origin throughout. The intersection of two
such algebras is the algebra for $U_\lambda+U_\mu$. The algebra
they generate is the one for $U_\lambda\cap U_\mu$, since
products of coset indicators are the indicators of the
intersections. The subgroups in question are exactly
$U_{\lambda\wedge\mu}$ and $U_{\lambda\vee\mu}$, respectively,
by the coordinate descriptions. Intersections and generated
subalgebras commute with this scalar extension, proving the
identities over $\QQ$. Distinct arrays give distinct kernels
and hence distinct fields.

\emph{Simultaneous points.}
For $X=\prod_h k_hT_{\lambda_h}$ take the simultaneous map
from $H_{\rm max}$ to the product of the geometric Jacobians.
The kernel is the intersection of the kernels
$U_{\lambda_h[k_h]}$, hence $U_\nu$ for
$\nu=\bigvee_h\lambda_h[k_h]$. The primary part of the image
at $p$ still injects under reduction, by injectivity on each
factor. Thus Lemma~\ref{lem:inertia} gives $d(\nu)$ as the
index of $X$, attained over $K_\nu$. Every point field of
$X$ containing $K_\mu$ gives a point also on $T_\mu$.
Applying the product calculation to $X\times T_\mu$ and
dividing by $[K_\mu:\QQ]$ shows that the relative degree is
divisible by the ratio in \eqref{eq:relativeprofiles}.
The compositum formula gives attainment over $K_{\mu\vee\nu}$.
Further extensions of arbitrary degree exist over any number
field, for instance by the Eisenstein criterion.

\emph{Completions.}
At $p\mid L$, inertia acts on the geometric set of $K_\mu$ by
translations with image $V_{p,\mu}$. For every place $w$ over
$p$ choose a geometric point in the corresponding decomposition
orbit. Its stabilizer in $G_{\QQ_p}$ is the absolute Galois group
of $F=(K_\mu)_w$ in this embedding. Its inertia stabilizer is
\[
 I_F=\ker(I_p\xrightarrow{z}V_p\longrightarrow V_{p,\mu}).
\]
This gives the asserted ramification index, independently of
the chosen point. Under the identification of the simultaneous
image for $X$ with $H_\nu$, the inertia image over $F$ is
\begin{equation}\label{eq:relativeC}
 C=\operatorname{im}\bigl(\ker(V_p\to V_{p,\mu})\to V_{p,\nu}\bigr)
   =\bigoplus_{i=0}^M p^{\mu_{p,i}}
                    (\ZZ/p^{\nu_{p,i}}\ZZ)e_i .
\end{equation}
It has order $p^{\sum_i\max(\nu_{p,i}-\mu_{p,i},0)}=p^{v_p(R)}$
and injective reduction. Apply Lemma~\ref{lem:local} to obtain
\eqref{eq:local} and the remaining local assertions.
\end{proof}

\Needspace{26\baselineskip}
\subsection{Computing the Galois index}
\begin{proposition}\label{prop:order}
With $F$ and $X$ as in \eqref{eq:local}, write
$\mu_i=\mu_{p,i}$, $\nu_i=\nu_{p,i}$. Set $\delta_0=v_p(\epsilon)$
and $\delta_i=0$ for $i>0$. Then
\[
 \frac{\ind_{\rm G} X_F}{\ind X_F}=p^b,\quad
 b=\max\bigl(\{0\}\cup
 \{\nu_j-\mu_i-\delta_i+v_p(j-i):
       0\le i<j\le M,\ \nu_j>\mu_i+\delta_i\}\bigr).
\]
\end{proposition}
\begin{proof}
The residue degree $f(F/\QQ_p)$ is the orbit length of Frobenius
on the set of inertia orbits of $H_\mu^z$. This set is the product
of the other primary components. On the component at $q\ne p$
the affine action factors through a $q$-group, since both the
translation group and the linear group acting there are
$q$-groups. Thus $f(F/\QQ_p)$ is prime to $p$. Frobenius over
$F$ acts on \eqref{eq:relativeC} by $\sigma^{f(F/\QQ_p)}$, of
the same order on $C$ as $\sigma|_C$, since this order is a
power of $p$. Lemma~\ref{lem:local} reduces the
claim to computing this order.

On the generator $p^{\mu_i}e_i$ the $e_j$ coefficient of
$\sigma^{p^a}-1$ for $j>i$ is
$p^{\mu_i+\delta_i}\binom{p^a}{j-i}$. Only pairs in the
displayed set need to be tested. For $1\le k\le p^a$ the
valuation of $\binom{p^a}{k}$ is $a-v_p(k)$, by factoring
out $p^a/k$ and using that $\binom{p^a-1}{k-1}$ is a unit.
If a pair to be tested has $j-i>p^a$, the pair $(i,i+p^a)$
also qualifies by monotonicity of $\nu$, and its coefficient
fails to vanish. Thus whenever the action is trivial all the
tests lie in the valuation range and give $a\ge b$. Conversely
$a\ge b$ makes every coefficient vanish, including those
with $j-i>p^a$ where the binomial coefficient is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Use $L=p$, $M=m$ and the largest row, consisting of $m$ ones
followed by a zero. Its module is an $\FF_p$-vector space of
dimension $m$. Inertia maps onto the whole space. For odd $p$,
$\sigma-1$ has a single nilpotent block of size $m$. At two it
kills $e_0$ and has a block of size $m-1$ on the remaining
coordinates when $m>1$. In characteristic $p$ we have
$\sigma^{p^a}-1=(\sigma-1)^{p^a}$, giving exactly the stated
order $s$. Apply Lemma~\ref{lem:local} and
Theorem~\ref{thm:profiles} with $\mu=0$.
\end{proof}

\begin{example}[A local gap at period two]\label{ex:gap}
For $p=2$ and $m=3$, write the inertia image as $\FF_2^3$.
The Frobenius action is
\[
            (x_0,x_1,x_2)\longmapsto (x_0,x_1,x_2+x_1).
\]
The finite quotient obtained in Lemma~\ref{lem:local} by taking
$a=s=2$ is $\FF_2^3\rtimes\ZZ/2\ZZ$. Its unramified factor of
order two fixes a totally ramified degree-eight splitting field.
That subgroup is not normal, since conjugation by $e_1$ changes
the Frobenius element by the translation $e_2$. Every Galois
splitting field must have even residue degree as well as
ramification index divisible by eight. The quotient itself gives
the degree-sixteen extension attaining both bounds.
\end{example}

The order in Theorem~\ref{thm:gap} describes the specified
family. It cannot be recovered from the period and ordinary
index alone. For $p=3$, $m=1$ the theorem gives both indices
equal to three over $\QQ_3$. Proposition~\ref{prop:cubic} gives
another torsor over the same local field, again with good
reduction of the Jacobian, period three and index three, but
with Galois index six.

\clearpage
\section{A plane cubic with indices three and six}\label{sec:cubic}
Here is a direct example for the question in
\cite[\S2.3]{ClarkA}. Its proof is independent of the preceding
existence arguments. Norm forms occur in Clark's constructions
over a Laurent series field \cite[Proposition~21 and Corollary~23]{ClarkAbelian}.
The elliptic model below also appears in Moisio's point count
with prescribed trace and norm over finite fields
\cite[Theorem~5.1]{Moisio}. We use a ramified cubic field and
compute the two splitting degrees at its residue characteristic.

\begin{proposition}\label{prop:cubic}
Let $A=\QQ[\theta]$ with $\theta^3+3\theta^2+3=0$. In the
projective plane of lines in $A$, let
\begin{equation}\label{eq:cubic}
  C:\quad N_{A/\QQ}(u)=\operatorname{Tr}_{A/\QQ}(u)^3 .
\end{equation}
Then $C$ is a smooth genus-one curve whose Jacobian has good
reduction at $3$. Over both $\QQ$ and $\QQ_3$ we have
\[
    \operatorname{per}C=\ind C=3,\qquad \ind_{\rm G}C=6 .
\]
Both indices are attained, and $C$ has no point over an abelian
extension of either field.
\end{proposition}

\begin{proof}
The polynomial is Eisenstein at $3$ and has discriminant
$-7\cdot3^4$. The unit $-7$ is a nonsquare modulo $3$. Thus the
permutation group of the roots is $S_3$ both globally and at $3$.
Locally its quadratic subfield $\QQ_3(\sqrt{-7})$ is unramified.
The cubic root field is totally ramified, so the image of inertia
under the local permutation representation $\rho$ is $A_3$.

\emph{The Jacobian.}
In the three embedding coordinates $x,y,z$ of $u$, the equation
becomes $xyz=(x+y+z)^3$. The linear change
$(X:Y:Z)=(-(x+y+z):x:z)$ gives
\[
                 E_0:\quad Y^2Z+XYZ+YZ^2=X^3 .
\]
This Weierstrass equation has discriminant $-26$, proving
smoothness and genus one. Swapping $x,y$ fixes the origin
$(1:-1:0)$ in the original coordinates and sends $Y$ to
$-Y-X-Z$, hence induces $[-1]$ on the Jacobian. All transpositions
do so by conjugacy, since $[-1]$ is central on the Jacobian.
The descent action on the Jacobian is therefore the sign twist
of $E_0$. Completing the square gives the affine model
\[
                 \operatorname{Jac}(C):\qquad
                 -7W^2=4X^3+(X+1)^2.
\]
The twist is by a unit at $3$, and the projective model is smooth
there, as is also seen after the unramified quadratic base change.
The distinction between the two models matters. In the power basis
$u=a+b\theta+c\theta^2$, equation~\eqref{eq:cubic} reduces to
$a^3=0$ since the reduced algebra is $\FF_3[t]/(t^3)$.

\emph{Lower bounds.}
Suppose $D/\QQ_3$ is finite and $C(D)\ne\varnothing$. Choose a
representative in $A\otimes_{\QQ}D$. If $\rho(I_D)\ne1$, it
permutes $x,y,z$ transitively. None can vanish, since otherwise
all vanish. Divide by the nonzero trace to obtain
$x+y+z=xyz=1$. The three coordinates have equal valuation and
are thus units. Inertia fixes their residues and permutes the
coordinates transitively, so $1=3\bar x=0$ in the residue field.
This contradiction gives $\rho(I_D)=1$ and $3\mid e(D/\QQ_3)$.

If $D/\QQ_3$ is Galois, then $[G_D,I_3]\subseteq I_D$.
Consequently $\rho(G_D)$ centralizes $A_3$ and lies in $A_3$.
Thus $D$ contains the unramified quadratic subfield and its
degree is divisible by six. If $D/\QQ_3$ were abelian, even
$[G_{\QQ_3},I_3]$ would lie in $I_D$, contrary to
$[S_3,A_3]=A_3$.

\emph{Attainment.}
The projective point $(1:-1:0)$ is fixed by the transposition
of the first two coordinates. It descends to the cubic root
field of the third root. The full splitting field has degree
six and is Galois. These upper bounds apply over both base fields.
The local lower bounds hold globally by summing the local degrees
above $3$, since completions of a Galois extension are Galois.
The same localization excludes finite abelian extensions, hence
also infinite ones by finite presentation. Over each base
the period divides three and is nontrivial, proving the claim.
\end{proof}

\section*{AI use declaration}
OpenAI's ChatGPT assisted with mathematical derivations, literature
searches, finite computations and the preparation of the text.

\end{document}